\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=23mm,top=24mm,bottom=22mm,headsep=8mm]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An infinite family of triregular graphs with three eigenvalues},pdfauthor={Gary Greaves}}
\newtheorem{theorem}{Theorem}
\newcommand{\F}{\mathbb F}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\A}{\mathcal A}
\newcommand{\eps}{\varepsilon}
\newcommand{\G}{\Gamma}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\title[Triregular graphs with three eigenvalues]{An infinite family of triregular graphs\\ with three eigenvalues}
\author{Gary Greaves}
\begin{abstract}
We answer a question of Cheng, Gavrilyuk, Greaves and Koolen by
constructing an infinite family of connected triregular graphs with three
distinct adjacency eigenvalues. To our knowledge, this is the first such
family. For each power of two \(q\ge2\), the graph has \(4q^6+4q^2-1\)
vertices and eigenvalues \(2q^4(q^2+1)\), \(q^3\) and \(-q^3\).
Its coherent rank is at least \(2q-1\).
\end{abstract}
\maketitle

A graph is \textbf{triregular} if it has exactly three distinct valencies.
Cheng, Gavrilyuk, Greaves and Koolen \cite[\S9, Problem~(XI)]{CGGK}
asked whether one can construct an infinite family of connected triregular
graphs with three distinct eigenvalues. Only finitely many examples were
previously known. Greaves and Yip \cite[Table~3]{GY} listed seven,
including the two multiplicative cones of Bridges and Mena \cite{BM}.
Guo \cite{Guo} recently constructed four connected graphs on 140
vertices with three eigenvalues and four valencies.

Theorem~\ref{main} answers Problem~(XI) in the affirmative. We adapt
the auxiliary graph construction of Greaves and Yip \cite{designs}.
Theorem~\ref{rank} shows that the coherent ranks in this family are
unbounded, answering \cite[\S9, Problem~(III)]{CGGK} and
\cite[Question~8.1]{GY} with the three eigenvalues allowed to vary.

\smallskip
\noindent\emph{The construction.}
Fix \(q=2^e\), \(e\ge1\), and put
\[
 V=\F_{2q^2}\oplus\F_2,\qquad
 \Omega=(\F_2\oplus\F_2^{2e-1})^2.
\]
For each \(i\in V\) we call \(\Omega_i=\{i\}\times\Omega\) a \textbf{group}.
Each group has \(q^4\) points. Our graph \(\G_q\) has vertex set
\(P\sqcup E\sqcup G\), where
\[
 P=\Omega_0,\qquad E=V^*\setminus\{0\},\qquad
 G=\bigcup_{i\in V\setminus\{0\}}\Omega_i.
\]
Here \(V^*\) denotes the space of binary linear functionals on \(V\).

Write \(\Tr\) for the absolute trace on \(\F_{2q^2}\).
For \(\nu\in\F_{2q^2}\) and \(i=(x,\alpha)\), \(j=(y,\beta)\) in \(V\), put
\[
 T_\nu(i,j)=\Tr\big(\nu(xy+\alpha y^2+\beta x^2+\Tr(x)\Tr(y))\big).
\]
These symmetric bilinear forms depend linearly on \(\nu\), and
\(T_1\) is alternating since \(\Tr(1)=1\) and \(\Tr(x^2)=\Tr(x)\).
For \(\nu\ne0\), suppose \(T_\nu(i,j)=0\) for all \(j\). Put
\(c=\Tr(\nu)\Tr(x)\) and \(t=\Tr(1/\nu)\). The trace pairing gives
\(\nu x+\alpha\sqrt{\nu}+c=0\) and \(\Tr(\nu x^2)=0\), using
\(\Tr(\nu y^2)=\Tr(\sqrt{\nu}\,y)\).
Thus \(x=\alpha/\sqrt{\nu}+c/\nu\), \(\alpha=ct\), and
\(\Tr(x)=(\alpha+c)t=0\). Hence \(i=0\), proving nonsingularity.

Choose a binary basis \(1,\nu_1,\ldots,\nu_{2e}\) of \(\F_{2q^2}\) and write
\[
 T=T_1,\qquad L=(T_{\nu_1},\ldots,T_{\nu_{2e-1}}),\qquad D=T_{\nu_{2e}}.
\]
Both \(V\) and \(\F_{2q}^2\) have dimension \(2e+2\) over \(\F_2\).
By equivalence of nonsingular alternating forms, we may identify
these spaces so that
\[
 T((r,s),(r',s'))=\Tr_{\F_{2q}/\F_2}(rs'+sr').
\]
For each \(\gamma\in\F_{2q}^\times\), the form
\(T(\gamma i,j)=T(i,\gamma j)\) is alternating and nonsingular
by the trace pairing.
Choose \(\eta\in\F_{2q}\setminus\{0,1\}\) such that \(1+\eta^{-1}\)
is primitive. This is possible since \(\eta\mapsto 1+\eta^{-1}\)
permutes \(\F_{2q}\setminus\{0,1\}\).
Put \(S(i,j)=T(\eta i,j)\). Since \(\eta\) and \(\eta+1\) are nonzero,
both \(S\) and \(S+T\) are nonsingular alternating forms.

Write \([\,\cdot\,]\) for an indicator and \(I,J\) for the identity
and all-ones matrices of the indicated sizes.
Define a sign matrix \(H=(H_{ij})_{i,j\in V}\) on \(P\cup G\).
For points \((i,\omega),(j,\omega')\) with
\(\omega-\omega'=(a,c,b,d)\in\Omega\), the corresponding entry is
\begin{equation}\label{sign}
 H_{ij}(a,c,b,d)=
 \begin{cases}
 -(-1)^{b+c\cdot d+S},&a=T,\\
 (-1)^{(c+L)\cdot d+D[c\ne L]},&a\ne T,
 \end{cases}
\end{equation}
where \(T,L,D,S\) are evaluated at \((i,j)\).
Since the forms are symmetric and \(T(i,i)=S(i,i)=0\), the matrix
\(H\) is symmetric with diagonal \(-1\).

Let \(\Lambda_q\) be the \textbf{auxiliary graph} on \(P\cup G\) with
adjacency matrix \((J+H)/2\). To obtain \(\G_q\), complement the
bipartite graph between \(P\) and \(G\) and adjoin \(E\) as an independent set.
Join \(f\in E\) to every point of \(\Omega_i\) if and only if \(f(i)=1\).
Thus the adjacency matrix \(A\) of \(\G_q\) has blocks on
\(\Omega_i\times\Omega_j\) given by
\[
       (J_{q^4}+\eps_i\eps_j H_{ij})/2,\qquad
       \eps_0=-1,\quad \eps_i=1\quad(i\ne0).
\]
Both theorems hold for every choice of basis, identification and
\(\eta\) satisfying the conditions above.

\begin{theorem}\label{main}
The graph \(\G_q\) is connected and triregular on \(4q^6+4q^2-1\)
vertices. Its degree classes are as follows.
\[
\begin{array}{c@{\qquad}r@{\qquad}r}
\toprule
\text{Class}&\text{Size}&\text{Valency}\\
\midrule
P&q^4&2q^6-2q^4+q^2\\
E&4q^2-1&2q^6\\
G&(4q^2-1)q^4&2q^6+2q^4+q^2\\
\bottomrule
\end{array}
\]
Its adjacency eigenvalues are \(2q^4(q^2+1)\) with multiplicity one
and \(\pm q^3\) with respective multiplicities
\(2q^6+2q^2-1\mp q(q^2+1)\).
\end{theorem}

The degree partition is equitable by a result of van Dam \cite[\S4.3, p.~108]{vD}.

\begin{proof}
We first compute the eigenvalues of each block \(H_{ij}\).
For \(r,t\in\F_2\) and \(s,v\in\F_2^{2e-1}\), consider the character
\[
 \chi(a,c,b,d)=(-1)^{ra+s\cdot c+tb+v\cdot d}.
\]
Since \(H_{ij}\) depends only on point differences, the corresponding
eigenvalue is \(\sum_{\omega\in\Omega}H_{ij}(\omega)\chi(\omega)\).
In \eqref{sign}, summing over \(b,d\) selects \(a=T,c=v\) if \(t=1\)
and \(a=1+T,c=v+L\) otherwise. The sum over \(b,d\) then contributes
a factor of \(2^{2e}=q^2\), giving the eigenvalue
\begin{equation}\label{character}
 q^2(-1)^{s\cdot v}
 \begin{cases}
 -(-1)^{S+rT},&t=1,\\
 (-1)^{r+rT+s\cdot L+D[v\ne0]},&t=0.
 \end{cases}
\end{equation}
The trivial character gives constant row sum \(q^2\) in every block.
In particular, \(\Lambda_q\) is regular.
For each nontrivial character, the exponent, up to a constant, is
\(S\) or \(S+T\) if \(t=1\), and a nonzero linear combination of
\(T,L_1,\ldots,L_{2e-1},D\) otherwise. In either case the resulting
form \(C\) is symmetric and nonsingular. By character orthogonality,
\(\big((-1)^{C(i,j)}\big)_{i,j\in V}\) squares to \(4q^2I\).
Thus \(H^2\) acts as \(4q^6I\) on the span of the copies of this
character on the groups. Taking all nontrivial characters gives
\begin{equation}\label{square}
 H^2x=4q^6x\quad\text{whenever \(x\) sums to zero on every group.}
\end{equation}

Counting neighbours in \(P,E,G\) gives the quotient matrix of \(A\)
\[
 Q=\frac{q^2}{2}\begin{pmatrix}
 q^2+1&0&(4q^2-1)(q^2-1)\\
 0&0&4q^4\\
 q^2-1&4&(4q^2-1)(q^2+1)
 \end{pmatrix}.
\]
Its row sums give the degrees. Put \(w=q(q^2-1,q^2,q^2+1)^\top\) and
\(\Delta=\operatorname{diag}(q^4,4q^2-1,(4q^2-1)q^4)\).
Then \(Qw=2q^4(q^2+1)w\) and \(Q^2=q^6I+ww^\top\Delta\).
Lifting \(w\) to a vector \(\widehat w\) constant on each class, we claim
\begin{equation}\label{identity}
                     A^2=q^6I+\widehat w\widehat w^\top .
\end{equation}
On vectors constant on each degree class, \(\widehat w\widehat w^\top\)
acts as \(ww^\top\Delta\), so the quotient proves \eqref{identity} there.
On the subspace supported on the groups and summing to zero on each,
\(A\) acts as \(H/2\) conjugated by the group signs, so \eqref{square}
gives \(A^2=q^6I\). On the remaining subspace a vector has
coordinates \(x\) on \(E\), value \(y_i\) throughout \(\Omega_i\) for \(i\ne0\),
and zero on \(P\), with \(\sum x_f=\sum y_i=0\). Writing
\(F=(f(i))_{f,i\ne0}\) as a real matrix, the action is
\[
       (x,y)\longmapsto(q^4Fy,F^\top x).
\]
Every row and column of \(F\) has \(2q^2\) ones. Two distinct nonzero
functionals are independent, as are two distinct nonzero vectors. Thus
\(FF^\top=F^\top F=q^2(I+J)\) and the square of this action is \(q^6I\). This proves \eqref{identity}.
Every pair of distinct vertices has a common neighbour. Thus the graph
is connected, with Perron eigenvalue \(2q^4(q^2+1)\). The remaining eigenvalues
are \(\pm q^3\), with multiplicities determined by \(\operatorname{tr}A=0\).
\end{proof}

\smallskip
\noindent\emph{The degree classes.}
The graph \(\G_q[E]\) is edgeless. In \(\G_q[P]\) two points are adjacent
when their difference satisfies
\(a+b+ab+c\cdot d=1\), by \eqref{sign} at \(i=j=0\).
This quadratic form has one anisotropic plane and \(2e-1\) hyperbolic
planes. Thus \(\G_q[P]\) is the complement of the affine polar graph
\(\mathrm{VO}^-(4e,2)\).

The remaining groups induce \(\G_q[G]\), whose six distinct eigenvalues are
\[
 \tfrac12(4q^2-1)q^2(q^2+1),\quad 0,\quad \pm q^2/2,\quad \pm q^3.
\]
The trivial character gives the first two. On each nontrivial character
space the adjacency matrix acts as \(\pm q^2/2\) times
\(\big((-1)^{C(i,j)}\big)_{i,j\ne0}\). Deleting row and column zero leaves
a matrix with row sum \(-1\) and square \(4q^2I-J\). Both signs occur
for \(C=S\) by taking \(t=1,r=0\) and varying \(s\cdot v\).

\smallskip
Recall that the \textbf{coherent closure} \(\A\) of a graph with adjacency matrix
\(A\) is the smallest real matrix algebra containing \(I,J,A\) and closed
under transpose and entrywise multiplication. Its dimension is the
\textbf{coherent rank} \cite{GY}.

\begin{theorem}\label{rank}
The coherent rank of \(\G_q\) is at least \(2q-1\).
\end{theorem}

\begin{proof}
We exhibit a matrix in \(\A\) whose restriction to an invariant
subspace is a permutation matrix with a cycle of length \(2q-1\).

Write \(\circ\) for entrywise multiplication and \(\Pi_X\) for the
diagonal projection onto \(X\). By interpolation, \(\A\) contains the
indicators of all level sets of its matrices. Thus \(I\circ A^2\)
separates \(P,E,G\), giving all three projections in \(\A\).
Extending matrices on \(P\cup G\) by zero on \(E\), we recover
\[
 H=(\Pi_G-\Pi_P)(2A-J)(\Pi_G-\Pi_P)\in\A.
\]

The relations of having the same group or the same point coordinate
have respective matrices
\[
 D_g=I_{4q^2}\otimes J_{q^4},\qquad D_p=J_{4q^2}\otimes I_{q^4}.
\]
Both belong to \(\A\). Indeed, on \(G\times G\) the entries of
\(A\Pi_E A\) are \(2q^2\) within groups and \(q^2\) between groups.
Adding \(\Pi_P J\Pi_P\) to the indicator of the former gives \(D_g\).
Also \(H\Pi_P H=q^4D_p\), since \(H_{i0}=H_{0j}=H_{00}\) and
\(H_{00}^2=q^4I\) by \eqref{character}.

Every block of \(D_p(H\circ D_g)D_p\) equals \(\sum_i H_{ii}\).
When \(a=0\), all summands agree by \eqref{sign}. When \(a=1\),
both signs occur. To see this, note that
\(T_\nu(i,i)=\Tr(\nu(x^2+\Tr(x)))\). The map \(x\mapsto x^2+\Tr(x)\)
has kernel \(\{0,1\}\) and image the trace-zero hyperplane.
Its annihilator under the trace pairing is \(\langle1\rangle_{\F_2}\),
so the remaining basis elements give independent trace coordinates.
Thus \((L(i,i),D(i,i))\) runs through \(\F_2^{2e-1}\times\F_2\).
For \(a=1\) we can therefore fix \(L(i,i)\ne c\) and vary \(D(i,i)\)
in \eqref{sign}.

Let \(Y\) indicate the entries of \(D_p(H\circ D_g)D_p\) of absolute
value \(4q^2\). Thus \(Y\in\A\) and \(Y\) indicates \(a=0\) on the groups.
Hence \(H'=(2Y-J)\circ H\in\A\) has entries
\(H'_{ij}(a,c,b,d)=(-1)^a H_{ij}(a,c,b,d)\).

For each \(i\in V\), take the character \(\chi(a,c,b,d)=(-1)^b\)
on \(\Omega_i\), extended by zero elsewhere. On the span of these
vectors, \(H\) and \(H'\) act respectively as
\[
 -q^2\big((-1)^{T(\eta i,j)}\big)_{i,j\in V}
 \qquad\text{and}\qquad
 -q^2\big((-1)^{T((\eta+1)i,j)}\big)_{i,j\in V}.
\]
Indeed, the factor \((-1)^a\) changes \(r=0\) to \(r=1\) in
\eqref{character}, with \(t=1\) and \(s=v=0\).
Since \(T(\eta k,j)=T(\eta j,k)\), character orthogonality gives the
\((i,j)\)-entry of the restriction of \(H'H/(4q^6)\) as
\[
 \frac{1}{4q^2}\sum_{k\in V}(-1)^{T((\eta+1)i+\eta j,k)}
 =[(\eta+1)i=\eta j]=[j=(1+\eta^{-1})i].
\]
Since \(1+\eta^{-1}\) is primitive, every nonzero label lies on a cycle
of length \(2q-1\). Fix \(i\ne0\). In row \(i\) of the first \(2q-1\)
powers of this permutation matrix, starting with the identity, the ones
occur in distinct columns. Hence the corresponding powers of \(H'H/(4q^6)\) are linearly
independent in \(\A\).
\end{proof}

\smallskip
\noindent\emph{Use of AI.}
The family of graphs was found with the assistance of OpenAI's Codex, which also drafted the manuscript.
The author verified
the proofs and takes full responsibility for the content of this paper.

\end{document}